\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tabularx,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{18,59,115}
\colorlet{Ink}{ink}
\definecolor{Teal}{RGB}{0,105,101}
\definecolor{Slate}{RGB}{65,78,94}
\colorlet{Foam}{Teal!7}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{upperresultagain}{Theorem~\ref{thm:upper}}
\newtheorem*{lowerresultagain}{Theorem~\ref{thm:lower}}
\newcommand{\Ot}{\widetilde O}
\newcommand{\E}{\mathbb E}

\usepackage[numbers,square,sort]{natbib}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\newcommand{\eps}{\varepsilon}
\newcommand{\zero}{\varnothing}
\newcommand{\one}{\{\eps\}}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}
  \textbf{Input}& #2\\
  \textbf{Task}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\setlist{leftmargin=*,itemsep=3pt,parsep=1pt,topsep=5pt}
\title{The complexity of compiling DFAs to regex circuits}
\author{Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}
\and Yuya Uezato\thanks{CyberAgent, Inc., Tokyo, Japan, and National Institute of Informatics, Tokyo, Japan.\newline Email: \texttt{uezato\_yuya@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Soh Kumabe and Yuya Uezato},
pdftitle={The complexity of compiling DFAs to regex circuits}}

\begin{document}
\maketitle

\begin{abstract}
We show that, up to polylogarithmic factors, $n^{29/13}$ gates
are both necessary and sufficient in the worst case to compile
an $n$-state binary DFA into a regex circuit. A regex circuit is a regular expression
with shared subexpressions. For some binary DFAs, every equivalent circuit requires
$\Omega(n^{29/13}/(\log n)^{19/13})$ gates. Over any fixed alphabet,
our deterministic conversion takes $\Ot(n^{29/13})$ time. In the
same time we can construct a shared circuit for all walks between
every pair of vertices in an $n$-vertex directed graph with $O(n)$ edges.
\end{abstract}

\noindent\textbf{AI use.}
OpenAI Codex assisted in developing and checking the proofs and
in writing the manuscript.

\section{Introduction}\label{sec:intro}

A \emph{regex circuit} is a regular expression with shared
subexpressions. We count one gate for each letter, constant, binary union,
binary concatenation, or Kleene star, regardless of how many times
its value is used. We write $\Ot$ to suppress polylogarithmic factors.

\boxproblem{DFA to regex circuit}
{An $n$-state deterministic finite automaton (DFA) over a fixed alphabet.}
{Construct a regex circuit that is language-equivalent to the DFA.}

\newcommand{\upperresult}{%
For every fixed finite alphabet, we can deterministically convert an
$n$-state DFA into an equivalent regex circuit with $\Ot(n)$ star gates
in time and total size
\[
                             \Ot(n^{29/13}).
\]}
\begin{theorem}\label{thm:upper}
\upperresult
\end{theorem}

\newcommand{\lowerresult}{%
For every sufficiently large $n$, there is a binary DFA on at most
$n$ states whose only final state is its initial state. Every regex
circuit equivalent to this DFA has size
\[
             \Omega\!\left(\frac{n^{29/13}}{(\log n)^{19/13}}\right).
\]}
\begin{theorem}\label{thm:lower}
\lowerresult
\end{theorem}

Kleene's construction~\cite{Kleene56,MY60} computes expressions for all
pairs of states. It admits one more state as an internal vertex at each
step and updates $n^2$ expressions. Sharing the previous expressions
gives a circuit of size $O(n^3)$ in $O(n^3)$ time.

For nondeterministic finite automata (NFAs) over a fixed alphabet,
Kumabe and Uezato~\cite[Theorems~1 and~2]{KU26} improved the time bound
to $O(n^3/(\log n)^{3/4})$ and proved a gate lower bound of
$\Omega(n^3/(\log n)^{3/2})$ for some binary NFAs.

The NFAs used for that lower bound have $\Theta(n^2)$ transitions.
An $n$-state binary DFA has only $2n$. Running a graph search from
each state takes $O(n^2)$ time and tells us which of the $n^2$
languages in the final table of Kleene's construction are nonempty.
For the conversion we need only the language accepted from the
initial state.

\begin{quote}
\bfseries\boldmath
Can we compile every binary DFA to a regex circuit in nearly
quadratic time, $\Ot(n^2)$?
\end{quote}

\Cref{thm:lower} shows that even writing down the circuit can take
a polynomial factor more than quadratic time. Together the two
theorems determine the exponent to be $29/13=2+3/13$, both for
the number of gates and for the time to produce an explicit circuit.
The bounds apply over every fixed alphabet of size at least two.
For the lower bound we may send all extra letters to a rejecting sink
and replace them by the empty language in any resulting circuit.

\paragraph{Path problems.}
The algorithm uses only the sparsity of the transition graph. In the same
time we can construct a shared circuit for all pairs of vertices in
any directed graph with $n$ vertices and $O(n)$ edges, even with a
distinct letter on each edge. This also gives the bound for NFAs
with $O(n)$ transitions, including $\eps$-transitions.
Tarjan~\cite{Tarjan81a,Tarjan81b} studied such path expressions and
gave a nearly linear-time algorithm for the single-source problem on
reducible flow graphs. We allow arbitrary directed cycles.
Mahr's cubic lower bound~\cite[Theorem~5.11, p.~288]{Mahr82} for all-pairs
path functions concerns addition and multiplication over positive
semirings with arbitrary matrix entries. Here the graph is sparse,
star gates are allowed, and our lower bound concerns a single
language specified by a particular labeling.

\paragraph{Straight-line programs and expression trees.}
Listing the gates in dependency order gives a straight-line program
for regular expressions~\cite{GMP10,JMMP21}. Its length is our gate
count. We allow unrestricted fan-out.
Jakobi, Meckel, Mereghetti, and Palano~\cite[proof of Theorem~7(ii)]{JMMP21}
used substitution to show that different repeated words in their
language require distinct star gates. We use substitution to restrict
the states at which a product can start, split, and end. We then
count the products that can occur in a given order.

For expression trees, Ehrenfeucht and Zeiger~\cite{EZ76} proved an
exponential lower bound for path languages. Gruber and
Holzer~\cite{GH08,GH13} obtained exponential lower and upper bounds
for binary DFAs. See also their survey~\cite{GH14}.
Unfolding a circuit of size $s$ gives a tree with at most $2^s-1$
nodes, so this comparison alone gives only a linear gate lower bound.
For instance, $X_0=a$ and $X_{i+1}=X_iX_i$ give the singleton
$\{a^{2^d}\}$ with $d+1$ gates~\cite[Example~3, pp.~387--388]{GMP10}.

\paragraph{Finite languages.}
For a DFA accepting a finite language, the states on accepting
walks induce an acyclic graph. A cycle there could be traversed
arbitrarily often. Process this graph in reverse topological order.
At each state take the union, over its outgoing edges, of each
letter followed by the expression at its destination. Add the empty
word at final states. Over a fixed alphabet this takes $O(n)$ gates.
Cycles are essential to \Cref{thm:lower}.

\subsection{Proof ideas}

\paragraph{Where does $29/13$ come from?}
First give each edge its own letter. We build a table of expressions
for walks between pairs of vertices. Temporarily, we require only
that it cover every simple path. Its entries may also contain walks
that repeat vertices.

Suppose we have covered paths up to some length. To cover a longer
path we choose three vertices $u,z,v$ in this order. We concatenate
the entries for $(u,z)$ and $(z,v)$, then extend the resulting portion
at both ends. Each vertex can be chosen from a window of $k$ positions.
A small family of triples meets every such choice of three windows.
It takes $\Ot(n^3/k^2)$ gates to do all these concatenations.

A row update extends the right end by one edge. A column update
extends the left end. How can we extend each end by $k$ to $2k$
edges without updating the whole table $k$ times?

Write $k\asymp B^5$. In one pass the right end advances
$\Theta(B^4)$ steps using samples of $\Ot(n/B)$ rows.
At suitable stops the left end can take $O(B^5)$ extra steps
using samples of $\Ot(n/B^2)$ columns. Each row or column costs
$O(n)$ to update, so both contributions cost $\Ot(n^2B^3)$.
The key is to offer enough stops for every path within this budget.
A second pass exchanges the roles of the ends.
Balancing extensions and joins gives
\[
        n^2 k^{3/5}\asymp n^3/k^2,\qquad
        k\asymp n^{5/13},\qquad n^2 k^{3/5}\asymp n^{29/13}.
\]
The NFA construction~\cite[Section~3.1]{KU26} extends both ends
by equal numbers of steps along two sequences of colors, each without
repetitions. Here we can choose the two distances independently.
This freedom lets us use all three windows.

\paragraph{How do we handle arbitrarily long walks?}
Erase loops from a walk until a simple path remains. If an expression
for each erased loop is available, we can insert it at the corresponding
vertex in the simple-path circuit. To construct the loop expressions
we induct on the number of distinct vertices visited. We break a walk
into blocks and fix one occurrence of each vertex visited in each block.
As in the joining argument of~\cite[Section~3.3]{KU26}, fixed
occurrences let two parts of the construction use the same cut.
Here we allow the two end blocks to contain vertices that have
yet to be admitted by the induction. This lets us join a whole
sequence of returns to the next vertex with a single star.

\paragraph{What forces a large circuit?}
We construct a binary DFA that alternately deletes the first bit of
a string and appends a new bit. On an accepting walk the input
specifies both bits. A long word therefore identifies the state at
which it starts, up to the two possible phases. Substitution implies
that a product gate producing a long word can use at most two triples
of states, each specifying the start, the join, and the end.

For any proposed small circuit we choose a cyclic walk on which
no product triple divides the circle into three long arcs.
A derivation of many repetitions must then grow a long interval by
short extensions at its ends. The products used for these extensions
occur in increasing gate order. We count how many choices the
circuit must offer to advance one end while the other stays in a
short range. Applying this count in both directions bounds the
distance the two ends can travel.

Here $B\asymp(n/(\log n)^2)^{1/13}$. The circle has $\Theta(B^5)$
cells of $\Theta(\log n)$ positions each. Traversing a constant
fraction of them forces $\Omega(n^2B^3/\log n)$ gates.

\paragraph{Organization.}
\Cref{model} gives the definitions and the sampling lemma.
\Cref{upper,lower} prove \Cref{thm:upper,thm:lower}, respectively.
The lower bound uses only the circuit model from \Cref{model}.
\Cref{conclusion} gives bounds in terms of the number of
transitions and poses two questions.

\section{Preliminaries}\label{model}

Logarithms have base two, and $[m]=\{1,\ldots,m\}$.
We use a word RAM with $\Theta(\log(2n))$-bit words large enough
to address all gates. An edge is given by its endpoints and its
label. Each gate record contains a type and at most two indices,
or a leaf label. Construction time includes writing these records.

\subsection{Automata and regex circuits}\label{derivations}

A DFA over $\Sigma$ has a finite set of states, an initial state,
a set of final states, and exactly one edge $v\xrightarrow{a}w$
out of each $v$ for each $a\in\Sigma$. A binary DFA has
$\Sigma=\{0,1\}$. We read the labels of a walk in order.
A word is accepted if the walk starting at the initial state
ends at a final state. We allow the empty walk, labeled $\eps$.
A walk of length $d$ has positions $0,\ldots,d$. We refer to the
subwalk between positions $i$ and $j$ as the portion $[i,j]$.
The portions $[i,j]$ and $[j,k]$ share their common endpoint.
A simple path visits no vertex twice.

A regex circuit is a directed acyclic graph with a designated output
gate. The two constant leaves denote $\zero$ and $\one$.
A letter $a\in\Sigma$ denotes $\{a\}$. In particular the binary
letters $0$ and $1$ denote $\{0\}$ and $\{1\}$.
The operations are union $X+Y$, concatenation
$XY=\{xy:x\in X,\ y\in Y\}$, and Kleene star
$X^*=\bigcup_{i\ge0}X^i$, where $X^0=\one$ and $X^{i+1}=X^iX$.
We call a concatenation a product. The circuit and the DFA are
equivalent if their languages are equal.

\paragraph{Substitution.}
In a derivation at a gate, choose a word at a leaf, one operand at
a union, both operands in order at a product, and a finite sequence
of derivations of the operand at a star. Occurrences of the same
gate make independent choices. If a subtree derives $y$ in a word
$xyz$, replacing that subtree by a derivation of $y'$ at the same
gate gives $xy'z$. For example, let $X=a+b$. In a derivation
of $ab$ at $XX$, changing the first occurrence of $X$ alone
gives a derivation of $bb$.

\subsection{Tables of languages}\label{tables}

A \emph{table} is a matrix of languages represented by gates of a
common circuit. Addition is entrywise, and
$(XY)_{ij}=\sum_z X_{iz}Y_{zj}$, where a sum denotes union
and an empty sum denotes $\zero$~\cite{Lehmann77,Kozen94}.
Write $I_n$ for the $n\times n$ table with $\one$ on the diagonal
and $\zero$ elsewhere. In a directed graph on $n$ vertices, give
each edge a distinct letter.
Let $A_{uv}$ be the sum of the edges from $u$ to $v$.
The table $A^*=\sum_{d\ge0}A^d$ gives all walks, with $A^0=I_n$.

A language \emph{covers} a walk if it contains its word.
A table $F$ covers a walk from $u$ to $v$ if $F_{uv}$ covers it.
The table is \emph{sound} if $F_{uv}\subseteq (A^*)_{uv}$ for every $u,v$. For instance, $I_3+A+A^2$ covers every simple
path on a graph of three vertices, and it may also cover a walk
$u\to v\to u$. Soundness allows such extra walks. A \emph{simple-path
cover} is a sound table covering all simple paths, including the empty
ones, computed using only leaves, sums, and products.

After computing $A^*$ we can replace each edge letter by its
original label, using $\one$ for an $\eps$-transition.
This substitution commutes with all circuit operations. Taking the
union over the required initial and final states costs $O(n^2)$
additional time and gates.

\subsection{Small sets meeting large sets}\label{samples}

We need a family of small subsets of the vertex set. The number
of sets allowed to miss a given test set depends on the size of
the test set, even when the family is much larger.

\begin{lemma}[Samples]\label[lemma]{sets}
Fix $\rho=2^{-16}$. Given an $n$-element set $V$ and $1\le r,m\le n$,
we can deterministically list $m$ subsets $J_1,\ldots,J_m$ of $V$,
each of size $\Ot(n/r)$, in time $\Ot(n+mn/r)$, such that
\[
     \bigl|\{i\in[m]:J_i\cap X=\varnothing\}\bigr|\le\rho r
     \qquad\text{for every $r$-element subset $X$ of $V$.}
\]
\end{lemma}
\begin{proof}
When $\rho r<1$, use $J_i=V$ for every $i$, since $r$ is bounded.
Otherwise put $p=\lceil\log(n+m)\rceil$. Let $K$ be the largest power of two
at most $\lfloor\rho r\rfloor+1$, so $K=\Theta(r)$ and $K\le r$.
We use the following consequence of the explicit disperser of
Ta-Shma, Umans, and Zuckerman~\cite[Definition~1.3 and Theorem~1.4,
p.~218]{TUZ07} with error $1/4$. There is a bipartite graph with
$2^p$ left vertices, left degree $d_{\mathrm L}=p^{O(1)}$, and
$N_{\mathrm R}\ge K/p^{O(1)}$ right vertices. Every $K$ left vertices
have at least $3N_{\mathrm R}/4$ distinct neighbors. In particular
$3N_{\mathrm R}/4\le Kd_{\mathrm L}$, so a neighbor index fits in a word.
Each neighbor can be computed in time polynomial in $p$.

Place $V$ and the $m$ indices disjointly on the left.
For each right vertex list its neighbors in $V$. Discard lists
longer than $4nd_{\mathrm L}/N_{\mathrm R}$. Fewer than $N_{\mathrm R}/4$ lists are discarded,
since the total length is at most $nd_{\mathrm L}$. Let $J_i$ be the union
of the surviving lists at neighbors of index $i$. Its size is at
most $4nd_{\mathrm L}^2/N_{\mathrm R}=\Ot(n/r)$. If $K$ indices missed an $r$-set $X$,
their neighborhood and that of $X$ would overlap in at least $N_{\mathrm R}/2$
right vertices. At least one of these vertices retains its list,
so some $J_i$ among the $K$ meets $X$, a contradiction.
Hence at most $K-1\le\rho r$ indices miss $X$.

Sorting incidences by right endpoint takes $\Ot(n)$ time.
For each index scan its at most $d_{\mathrm L}$ retained lists, using an
array of last-seen indices to suppress duplicates. This takes
$\Ot(n/r)$ time per index.
\end{proof}

We call $r$ the threshold of the samples. When $m=r$, any three
given $r$-sets are all met by at least one sample, since $3\rho<1$. Thus
$\bigcup_i J_i^3$ meets every product of three $r$-sets and can
be listed in time $\Ot(n^3/r^2)$. Likewise $\bigcup_i J_i^2$
meets every product of two $r$-sets and takes $\Ot(n^2/r)$ time
to list. Here the powers are Cartesian powers.

\section{The upper bound}\label{upper}

\begin{upperresultagain}
\upperresult
\end{upperresultagain}

We work with an $n$-vertex directed graph with $O(n)$ edges.
We first reduce the computation of $A^*$ to constructing a
simple-path cover. We then reduce this construction to the problem
of extending both ends of a path. The last subsection gives the
sequence of row and column updates for these extensions.
The algorithm depends only on the graph. The choices of positions,
vertices, and subsets of updates along a particular walk are used
only to prove coverage.

\subsection{From simple paths to all walks}\label{loops}

\begin{lemma}[Closure]\label[lemma]{transfer}
Let the graph have $O(n^2)$ edges. Given a simple-path cover of
size $S=n^{O(1)}$, we can construct $A^*$ in $\Ot(S+n^2)$ time and
gates using $\Ot(n)$ stars.
\end{lemma}
\begin{proof}
We use the cover as a template. Suppose that for each $v$ we have
a language $C_v$ of closed walks at $v$ containing $\eps$. In a fresh
copy of the template, substitute $C_u e C_v$ for each edge $e:u\to v$,
and add $C_v$ to the diagonal entry at $v$. The result is sound.

This copy covers a walk if $C_v$ covers every closed portion
based at $v$, for every $v$. Indeed, at the current vertex $v$, skip
to its last visit and then take the next edge, if any. No vertex
we leave can occur again. The retained edges form a simple path
and the skipped portions are supplied by the $C_v$. For instance,
on the walk
\[
       u \to v \to w \to v \to x \to y \to x
\]
we retain $u\to v\to x$ and insert a closed walk at each of $v,x$.

\paragraph{Initialization.}
Call a walk \emph{light} if it visits at most $s$ distinct vertices.
We need a sound table $F$ covering all light walks. To get started,
maintain languages $C_v$ covering all light closed walks at $v$,
and let $F$ be the template with these languages inserted.
Start with $s=0$ and $C_v=\one$. To increase $s$ by one, set
\[
                  C'_v=\left(\sum_z A_{vz}F_{zv}\right)^* .
\]
Indeed, split a closed walk on at most $s+1$ vertices at successive
visits to $v$. After the first edge $v\to z$ of each piece, the
remaining walk visits $v$ only at its end. Every positive-length
closed portion of this remainder avoids $v$ and hence visits at most
$s$ vertices. Thus $F_{zv}$ covers the remainder, even when it is
empty. Hence $C'_v$ covers the closed walk. Replace $C$ by $C'$
and rebuild $F$. We need only the
diagonal of $AF$, so each step costs $O(S+n^2)$ and uses $n$ stars.
Stop at $s=\min(16,n)$.

\paragraph{One round.}
Suppose $16\le s<n$. Put $r=\lfloor s/16\rfloor$ and
$a=\lceil r/2\rceil$. We will increase the bound from $s$ to $s+a$.
Write
\[
                  \Delta(R)_v=\sum_z R_{vz}R_{zv}.
\]
Computing these $n$ diagonal entries costs $O(n^2)$.
Use the template with $C=\Delta(F)$ to form a table $H$.
It covers the concatenation of any two light walks, since every
closed portion of the concatenation splits into at most two light walks.
Consequently $D=\Delta(H)$ covers every closed walk that is the
concatenation of at most four light walks.

Take $r$ samples $J_1,\ldots,J_r$ of threshold $r$ and put
$E=\bigcup_i J_i^2$. At step $i$ compute
\begin{align}
 Z_p&=\left(\sum_z H_{pz}D_zH_{zp}\right)^*
      &&(p\in J_i),\label{eq:piv}\\
 U_y&=D_y+\sum_{p\in J_i}D_y H_{yp}Z_p H_{py}D_y
      &&(\text{all }y),\label{eq:open}\\
 D'_y&=U_y+\sum_{z:(y,z)\in E}H_{yz}U_z H_{zy}
      &&(\text{all }y).\label{eq:restore}
\end{align}
Replace $D$ by $D'$ simultaneously. All the languages are sound
loops at the indicated vertices, and $D_y\subseteq U_y\subseteq D'_y$.

\paragraph{Fixed occurrences.}
Fix a set $V$ of between $s$ and $s+a$ vertices.
Scan the samples in order, selecting one fresh vertex of $V$
whenever possible until we have selected $|V|-s$ vertices.
If we selected too few, at least $s$ vertices would remain unselected.
Fix any $r$ of them. Every sample at which we made no selection
missed this $r$-set. There would be at least $r-a+1>\rho r$ such
samples, contradicting \Cref{sets}. Initially admit the $s$ unselected
vertices. Admit the others at their selected steps.

A \emph{block} is a walk on exactly $s$ distinct vertices of $V$.
Consecutive blocks share their common endpoint. Fix one occurrence
of each visited vertex in each block as its representative.
For a nonempty list of consecutive blocks, a vertex $y\in V$
\emph{succeeds} if it appears in both end blocks and $D_y$ covers
the portion between its representatives in those blocks. For one
block this portion is empty.

\begin{quote}
\emph{For every nonempty list of consecutive blocks on $V$ and every
choice of representatives, if all interior blocks use only admitted
vertices, at most $s/4$ vertices of $V$ fail.}
\end{quote}

We keep the same representatives when passing to a sublist.
A step without an admission preserves the invariant, since the
admitted set stays fixed and each $D_y$ can only grow.
The end blocks may use any vertices of $V$. Initially the
interior blocks together visit at most $s$ vertices. For any $y$
present at both ends, the portion between its representatives
therefore consists of at most three light walks and is covered by
$D_y$. Each end block omits at most $a$ vertices of $V$, so the
number of failures is at most $2a\le r+1\le s/4$ for $s\ge16$.

\paragraph{Admitting $p$.}
Mark the interior blocks containing the new vertex $p$.
Between consecutive marks, the intervening list of unmarked
blocks satisfies the old condition. If nonempty, it has a
successful vertex $z$. Follow the walk from the representative of
$p$ in the first mark to the first representative of $z$, use
$D_z$, and continue to the representative of $p$ in the second
mark. Each of the two portions outside $D_z$ lies in at most two
blocks, so $H_{pz}D_zH_{zp}$ covers this passage. For adjacent
marks, $H_{pp}$ covers the whole passage and we can take $z=p$
with empty remaining factors. Thus \eqref{eq:piv} covers the
portion from the first mark to the last, including the case of
a single mark.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.09cm,y=1cm,>=Stealth,font=\small]
  \foreach \x in {0,...,9}{
    \draw[Slate!75] (\x,0) rectangle ++(1,.56);}
  \foreach \x in {3,6}{
    \filldraw[draw=Teal,fill=Foam,thick] (\x,0) rectangle ++(1,.56);}
  \foreach \x/\name in {.5/y,2.5/y,3.5/p,4.5/z,5.5/z,6.5/p,7.5/y,9.5/y}{
    \node at (\x,.28) {$\name$};}
  \foreach \a/\b/\name in {.5/2.5/D_y,3.5/6.5/Z_p,7.5/9.5/D_y}{
    \draw[Ink,thick,|-|] (\a,.83)--node[above]{$\name$}(\b,.83);}
  \draw[Teal,thick,|-|] (4.5,-.32)--node[below]{$D_z$}(5.5,-.32);
  \foreach \a/\b/\name in {2.5/3.5/H_{yp},6.5/7.5/H_{py}}{
    \draw[Slate,->] (\a,.83)--node[above]{$\name$}(\b,.83);}
  \draw[Teal,->] (3.5,-.32)--node[below]{$H_{pz}$}(4.5,-.32);
  \draw[Teal,->] (5.5,-.32)--node[below]{$H_{zp}$}(6.5,-.32);
\end{tikzpicture}
\caption{The update at $p$ with two marked blocks. The letters in
the boxes denote representative occurrences. The upper line gives a
term of $U_y$. The lower line shows one iteration of $Z_p$.}
\label{fig:blocks}
\end{figure}

If there is no mark, the old invariant already suffices.
Otherwise the prefix strictly before the first mark and the suffix strictly
after the last are both nonempty. Both satisfy the old condition,
even if $p$ occurs in an end block. All but at most $s/2$ choices
of $y$ succeed in both lists. Their two old loops connect to $Z_p$
by two portions of at most two blocks each
(\Cref{fig:blocks}). Thus with $U$ in place of $D$ at most $s/2$
vertices fail.

\paragraph{Restoring the bound.}
Remove the two end blocks. If a list remains, at least $|V|-s/2$
vertices $z$ succeed there with $U$. For any $y$ present in both
removed blocks, each such $z$ with $(y,z)\in E$ gives a successful
term in \eqref{eq:restore}. Once again the two connecting portions
lie in at most two blocks each. Fewer than $r$ present vertices
$y$ can fail, since $E$ meets every product of two $r$-sets.
Including absent vertices, at most $2a+r-1\le 2r\le s/4$ fail.
For lists of length at most two the initial $D$ already suffices.

\paragraph{Completing the round.}
Consider a closed walk at $v$ visiting at most $s+a$ vertices.
Use its vertex set as $V$, enlarging it to size $s$ if necessary.
End a block as soon as $s$ distinct vertices have been seen and
start the next block at the same position. Each full block makes
progress since $s\ge 2$. A final light portion may remain.
Now all vertices of $V$ have been admitted, so a successful $z$
for the list of full blocks gives coverage by
\[
                    C_v=\sum_z H_{vz}D_zH_{zv}.
\]
The last factor also covers the final light portion. If there is no
full block, take $z=v$. Using these $C_v$ in a new template copy
covers all walks on at most $s+a$ vertices.

There are $O(\log n)$ rounds since $a=\Omega(s)$. Each round uses
two copies of the same original template. The cost outside them is
\[
   O\!\left(n^2+n\sum_i|J_i|+r|E|\right)=\Ot(n^2),
\]
including the construction of the lists. Only $\sum_i|J_i|=\Ot(n)$
new star gates are used per round.
\end{proof}

\subsection{Joining two paths and extending both ends}\label{join}

Let $X$ be a table. For a set of rows, replace each selected
row of $X$ by the corresponding row of $X(I_n+A)$. A column update
uses $(I_n+A)X$ on the selected columns. All other entries keep
their old gate references. For a single row or column, scanning
the edges and assembling the $n$ new sums costs $O(n)$ time and
gates. We use temporary references so that all reads are from the
old row or column. Each updated entry still includes its old value.

Thus with the left endpoint fixed at a selected row we can advance
the right endpoint by one edge. With the right endpoint fixed at
a selected column we can move the left endpoint back by one edge.
For instance, from a word $w$ at $(u,v)$ and edges
$x\xrightarrow{e}u$ and $v\xrightarrow{f}y$, updating row $u$
and then column $y$ puts $ewf$ at $(x,y)$.

\begin{lemma}[Extending both ends]\label[lemma]{ext}
For $1\le\ell\le n$, a fixed sequence of row and column updates
of total cost $\Ot(n^2\ell^{3/5})$ has the following property.
Suppose $w\in X_{uv}$ and $P:x\to u$ and $Q:v\to y$ are simple
paths with $\ell\le |P|,|Q|\le2\ell$. Then the final entry at
$(x,y)$ contains $PwQ$, where we identify paths with their edge
words. The paths may have different lengths and may intersect.
\end{lemma}

We prove \Cref{ext} in \Cref{schedule}. First we use it to finish
the construction.

\begin{proof}[Proof of \Cref{thm:upper} assuming \Cref{ext}]
Put $k=\lceil n^{5/13}\rceil$ and assume $n$ is sufficiently large.
Starting with $I_n+A$, cover all simple paths of length at most $8k$
by applying \Cref{ext} for powers of two $\ell\le4k$. Indeed, split
each path of length at least two into halves of lengths differing by
at most one. If $\ell$ is the largest power of two at most the shorter
length, both belong to $[\ell,2\ell]$. Extend the empty walk at
the split. All previous entries remain available.

Take $k$ samples $J_1,\ldots,J_k$ of threshold $k$ and put
$\mathcal J=\bigcup_{i=1}^k J_i^3$. Suppose $F$ covers all simple paths of
length at most $\lambda$, where $\lambda\ge8k$. Compute
\[
           R_{uv}=\sum_{z:\,(u,z,v)\in\mathcal J} F_{uz}F_{zv}.
\]
Extend $R$ by \Cref{ext} at scale $k$ and add the result to $F$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.03cm,y=1cm,>=Stealth,font=\small]
  \foreach \a in {1.2,4.8,8.4}{
    \filldraw[fill=Foam,draw=Teal!65] (\a,-.18) rectangle ++(1.2,.36);}
  \draw[->,Slate,thick] (0,0)--(10.8,0);
  \foreach \x/\name in {0/x,1.9/u,5.25/z,9.15/v,10.8/y}{
    \fill[Ink] (\x,0) circle(2pt);
    \node[above,text=Ink] at (\x,.19){$\name$};}
  \foreach \a/\b/\name in {0/1.9/{[k,2k]},1.9/5.25/F_{uz},5.25/9.15/F_{zv},9.15/10.8/{[k,2k]}}{
    \draw[Ink,|-|] (\a,-.4)--node[below]{$\name$}(\b,-.4);}
\end{tikzpicture}
\caption{A triple $(u,z,v)$ meets three windows of $k$ positions
each. We join the two middle portions at $z$. The two extensions
need not have equal lengths.}
\label{fig:triple}
\end{figure}

Consider a simple path of length $\lambda<d\le\lfloor3\lambda/2\rfloor$.
Use the $k$ positions at distances $k,\ldots,2k-1$ from each end
and the $k$ consecutive positions starting at $\lfloor d/2\rfloor$
(\Cref{fig:triple}). These windows are disjoint and in order.
Each contains $k$ distinct vertices, so $\mathcal J$ supplies a
triple. The two middle lengths are at most $\lfloor d/2\rfloor-1$
and $\lceil d/2\rceil-k$, respectively. Both are at most
$\lfloor d/2\rfloor\le\lambda$, and both outer lengths lie in $[k,2k]$.
Thus we can replace $\lambda$ by $\lfloor3\lambda/2\rfloor$. After $O(\log n)$
rounds we have a simple-path cover at total cost
\[
           \Ot\!\left(n^2 k^{3/5}+n^3/k^2\right)
                =\Ot(n^{29/13}).
\]
Apply \Cref{transfer}, substitute the input letters, and take the
union of the entries from the initial state to the final states.
\end{proof}

\subsection{The sequence of row and column updates}\label{schedule}

\begin{proof}[Proof of \Cref{ext}]
For simple paths $P:x\to u$ and $Q:v\to y$, number positions
on $P$ backwards from $u$ and on $Q$ forwards from $v$.
Write $P_\alpha$ and $Q_\beta$ for the corresponding vertices, so
\[
           P_0=u,\quad P_{|P|}=x,\qquad Q_0=v,\quad Q_{|Q|}=y.
\]
A sequence of updates \emph{allows an advance of $(\alpha,\beta)$}
if the following holds for every initial table $X$, every
$w\in X_{uv}$ and every such pair of paths with $|P|\ge\alpha$
and $|Q|\ge\beta$. The final entry at $(P_\alpha,Q_\beta)$ contains
the word formed by the length-$\alpha$ suffix of $P$, then $w$,
then the length-$\beta$ prefix of $Q$.
Updating row $P_\alpha$ lets us increase $\beta$ by one.
Updating column $Q_\beta$ lets us increase $\alpha$ by one.
Each entry retains its previous words, so we can also ignore
any update. A set of vertices \emph{hits} an interval of positions
on a path if it contains a vertex in that interval. Otherwise
it \emph{misses} the interval.

Let $B$ be the largest power of two with $B^5\le\ell$. Put $T=B^2$
and $g=8T^2$. For $B<16$ we may update all rows and all columns
$2\ell$ times, since $\ell$ is bounded. Otherwise $2g\le\ell$.

We give one sequence allowing $(p,g)$ for every $g\le p\le2\ell$.
It depends only on the vertex set and $\ell$. Reversing all edges
and words and transposing the table exchanges row and column
updates. Thus swapping rows and columns gives a sequence allowing
$(g,p)$. Use the two sequences in order with advances
\[
         (|P|-g,g) \quad\text{and}\quad (g,|Q|-g).
\]
Both $|P|-g$ and $|Q|-g$ lie in $[g,2\ell]$. The second sequence
starts with the word obtained by the first and uses the remaining
simple subpaths. This gives $PwQ$. We now realize $(p,g)$.

We allocate $T$ slots between an opening and a closing stage.
Together they must advance the right end by $g$ steps. At a suitable
stopping column we can let the left end take up to
$h_{\max}=\lceil4\ell/T\rceil$ extra steps. Finding such a stop
in half the slots will suffice even for $p=2\ell$. If a slot
cannot supply its intermediate stops on the right, we will combine
consecutive slots. We control the cost of offering these combinations
by using dyadic intervals.

\paragraph{One stage.}
Take $B$ row samples $\mathcal R_1,\ldots,\mathcal R_B$ of threshold $B$.
A stage has a scale $d$ and a column set $\mathcal C$. For each
$t=1,\ldots,B$, in order, perform
\[
  \underbrace{10dB\text{ updates of rows }\mathcal R_t}_{\text{advance on }Q}
  \quad\text{followed by}\quad
  \underbrace{2B\text{ updates of columns }\mathcal C}_{\text{advance on }P}.
\]
At the end perform $5T$ more updates of columns $\mathcal C$.
Some stages also have a final group of column updates specified below.

Prescribe a positive advance of at most $4dT$ steps on $Q$.
Suppose $\mathcal C$ hits every interval of $2dB$ consecutive positions
along this advance. For every window of $2T$ consecutive positions
on $P$, there exist entry and exit positions in that window
such that the first $B$ groups realize the prescribed advance
on $Q$ while moving from entry to exit on $P$.
If the final vertex on $Q$ belongs to $\mathcal C$, the last
$5T$ updates of $\mathcal C$ can then extend $P$ further.

First divide the advance on $Q$ into moves. While more than $10dB$
steps remain, advance by between $8dB$ and $10dB$ steps to a vertex
in $\mathcal C$. Finish with one move. There are at most $B/2$ moves since
all but the last advance by at least $8dB$ and the last is positive.
Only the intermediate stops need to belong to $\mathcal C$.

Split the window on $P$ into $2B$ blocks of $B$ positions.
Number the blocks from zero. Choose $\sigma\in\{0,\ldots,B-1\}$ uniformly. For $t\in[B]$,
test whether $\mathcal R_t$ hits block $\sigma+t$. At most $\rho B$
samples miss each block of $B$ distinct vertices. The block and $t$
determine $\sigma$, so the expected number of misses is at most
$2B(\rho B)/B=2\rho B$. Fix a shift with at least $B/2$ hits.

Assign the moves in order to successive hits. At each such hit,
choose a position on $P$ whose vertex is in the row sample. The $10dB$ row
updates suffice for the move on $Q$. For successive hits at times $t,t+\delta$,
these positions differ by at most $(\delta+1)B$. During the
$\delta$ intervening groups of column updates, keep the right
end at the same intermediate stop in $\mathcal C$. We can then advance
on $P$ by up to $2B\delta\ge(\delta+1)B$ steps, enough to reach
the next hit. The first and last chosen positions on $P$ are the
entry and exit.

\paragraph{The fixed sequence.}
There are $T$ slots. Include one stage for each aligned dyadic
interval $I=(j-d,j]$ of slots, where $d$ is a power of two at
most $B$ and $j$ is a multiple of $d$ in $[T]$. Order stages
by right endpoint, breaking ties arbitrarily. This respects the
order of disjoint intervals. We will use a partition into such
intervals, skipping all other stages.

Take $T(1+\log B)\le n$ column samples of threshold $B$
by \Cref{sets}. Assign $|I|$ samples to each $I$, using each
index once. The stage for $I$ has scale $|I|$ and column set
$\mathcal C_I$ equal to their union. If $\mathcal C_I$ misses a block
$J$ of $B$ consecutive positions on $Q$, all $|I|$ samples miss it. Hence
\begin{equation}\label{budget}
                 \sum_{I:\,\mathcal C_I\text{ misses }J}|I|\le\rho B .
\end{equation}
In particular, $\mathcal C_I$ hits $J$ whenever $|I|=B$.
Take a separate family of $T$ column samples $K_1,\ldots,K_T$
of threshold $T$. At the end of each singleton stage $\{j\}$
include $5T+h_{\max}$ more updates of columns $K_j$.

Include an opening and a closing stage, both of scale $T$ with
all columns, before and after the dyadic stages. Precede the
opening stage by $2T$ updates of all columns. This completes the
sequence. It remains to show how a path can use it.

\paragraph{Choosing the stops on the right.}
For a shift $\tau\in\{0,\ldots,T-1\}$ put
\[
   \beta_j=(2T+\tau+3j)T,\qquad \mathcal W_j=[\beta_j,\beta_j+T),\qquad 0\le j\le T .
\]
Each $\mathcal W_j$ is a band of $T$ consecutive positions on
$Q$ between $0$ and $g=8T^2$.
We enter $I=(j-d,j]$ in $\mathcal W_{j-d}$ and leave in $\mathcal W_j$.
The advance on $Q$ is then positive and at most $(3d+1)T\le4dT$.

Call $I$ bad if $\mathcal C_I$ misses some aligned block of $dB$
consecutive positions contained in
\[
                         [\beta_{j-d},\beta_j+T).
\]
Blocks start at multiples of their length. If $I$ is good,
$\mathcal C_I$ hits every interval of $2dB$ consecutive positions
in this range, since each such interval contains an aligned block.
It also hits $\mathcal W_j$, since $dB$ divides $T$ and $\beta_j$
is a multiple of $T$. A singleton $\{j\}$ is \emph{available}
if $K_j$ hits $\mathcal W_j$.

We claim that for some shift $\tau$ there is a partition into good
intervals with at least $T/2$ available singletons.
Choose $\tau$ uniformly. For each bad interval $I$ of length $d$,
the sample union $\mathcal C_I$ misses an aligned block of $dB$ positions,
hence all $d$ of its aligned $B$-blocks. Charge one unit to
each of $d$ such blocks. Fix one $B$-block $J$. For each $I$
with $\mathcal C_I$ missing $J$, the range contains $J$ for at most $5|I|$ shifts,
since the range has width $(3|I|+1)T$ and moves by $T$ per shift.
By \eqref{budget} the total charge to $J$ over all shifts is at
most $5\rho B$. There are at most $8T^2/B$ such blocks.
Dividing by $T$, the expected sum of bad lengths is at most
$40\rho T$. The expected number of unavailable singletons is at
most $4\rho T$. There are at most $4T$ distinct end bands.
At most $\rho T$ samples $K_j$ miss each band, and the band
and the index $j$ determine the shift.

Twice the sum of bad lengths plus the number of unavailable
singletons has expectation at most $84\rho T<T/2$. Fix a shift
for which this quantity is less than $T/2$. Every bad interval
has length less than $B$. Take the inclusion-maximal members of
the family of dyadic parents of bad intervals, then take the
remaining slots as singletons (\Cref{fig:slots}). The chosen parents are disjoint
and good, since a bad parent would have a larger parent in the
family. Every remaining singleton is good. The parents occupy at
most twice the sum of bad lengths, proving the claim.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.16cm,y=.65cm,>=Stealth,font=\small]
\foreach \i in {1,...,8}{
 \node[Slate] at (\i-.5,-.43) {$\i$};
 \draw[Slate!70] (\i-1,0) rectangle (\i,.65);}
\foreach \i in {2,7,8}{
 \draw[Ink,thick] (\i-.62,.16)--(\i-.38,.49)
                   (\i-.62,.49)--(\i-.38,.16);}
\foreach \i in {0,2,4,6}{\draw[Slate!70] (\i,1) rectangle ++(2,.65);}
\foreach \i in {0,4}{\draw[Slate!70] (\i,2) rectangle ++(4,.65);}
\draw[Ink,thick] (6.88,1.16)--(7.12,1.49) (6.88,1.49)--(7.12,1.16);
\foreach \x/\y/\w in {0/1/2,2/0/1,3/0/1,4/2/4}{
  \draw[Teal,very thick,fill=Foam] (\x,\y) rectangle ++(\w,.65);
  \draw[Teal,->,thick] (\x+.13,\y+.325)--(\x+\w-.13,\y+.325);}
\foreach \y/\d in {0/1,1/2,2/4}{\node[left] at (-.1,\y+.325) {$d=\d$};}
\end{tikzpicture}
\caption{The partition rule on eight consecutive slots (schematic).
Crosses mark bad intervals. The arrows show the selected partition. The parent
of the bad pair $7,8$ covers slots $5$ through $8$.}
\label{fig:slots}
\end{figure}

The opening stage reaches $\beta_0$. At each chosen interval stop at
a hit of $\mathcal C_I$ in its end band, except that at an available singleton
we stop at a hit of $K_j$ there. This final stop need not belong
to $\mathcal C_I$. The closing stage reaches $g$.
Both outer advances have length at most $4T^2$. The one-stage
argument applies to all these prescribed moves.

\paragraph{Fitting the left distance.}
Let $m\le T+2$ be the number of stages used, including the two
outer stages. Distribute $p-3Tm$ as integers $0\le h_i\le h_{\max}$ over
the available singletons, with $h_i=0$ elsewhere. This is possible
since $p\ge8T^2\ge3Tm$ and $T h_{\max}/2\ge2\ell\ge p$.
Put $\alpha_0=0$ and $\alpha_i=\alpha_{i-1}+3T+h_i$, so $\alpha_m=p$.
Apply the one-stage argument to stage $i$ with window
$[\alpha_{i-1},\alpha_{i-1}+2T)$ on $P$. Use the entry and exit
it supplies. The initial unrestricted column updates reach the
first entry. From each exit to the next entry, or to
$p$ after the last stage, the distance is between $T+h_i$ and
$5T+h_i$. At an ordinary stop the current vertex belongs to
$\mathcal C$ and $h_i=0$, so the last $5T$ updates of $\mathcal C$
suffice. At an available singleton we skip those updates and
use the extra $5T+h_{\max}$ updates of $K_j$. Thus both prescribed distances are attained.

\paragraph{Cost.}
In units of $n^2$, an interval of length $d$ costs $\Ot(dB)$.
Indeed each $\mathcal R_t$ has size $\Ot(n/B)$ and $\mathcal C_I$ has size
$\Ot(dn/B)$. The $B$ groups of row updates cost $\Ot(dB)$
and all column updates at $\mathcal C_I$ cost $\Ot(Td/B)=\Ot(dB)$.
At each level there are $T/d$ intervals. The extra singleton
updates cost $\Ot(T+h_{\max})$ in total and the outer stages cost
$\Ot(TB+T)$. All lists can be built within these bounds by
\Cref{sets}. Since $T=B^2$ and $\ell<(2B)^5$, the total cost
is $\Ot(n^2 B^3)=\Ot(n^2\ell^{3/5})$. Counting each updated row
or column separately, the sequence uses $\Ot(n\ell^{3/5})$ updates.
\end{proof}

\section{The lower bound}\label{lower}

\begin{lowerresultagain}
\lowerresult
\end{lowerresultagain}

We give one explicit DFA for each parameter $h$.
The walk used to prove the lower bound will depend on the circuit.
We first show how a long repetition of a suitable closed walk forces
a sequence of products extending a word at its two ends.
We then choose the walk so that the products of a small circuit
cannot extend either end far enough.

\subsection{A binary DFA and the triples of a product}\label{shift}

Let $q=2^h$ for a large integer $h$. Use all binary strings of lengths
$h$ and $h-1$ as states, with initial and only final state $0^h$.
For $|x|=h-1$ and bits $a_1,a_2\in\{0,1\}$ the transitions are
\[
           a_1x\xrightarrow{a_1}x\xrightarrow{a_2}xa_2.
\]
A rejecting sink supplies all missing transitions and has both
self-loops. This gives a complete binary DFA on $3q/2+1$ states.
An accepting walk never visits the sink. In the remaining graph
each letter determines at most one successor and at most one
predecessor at every state. Call the length of a state its \emph{phase}.

For example, when $h=3$ we can read
\[
   101\xrightarrow{1}01\xrightarrow{1}011
      \xrightarrow{0}11\xrightarrow{0}110
      \xrightarrow{1}10\xrightarrow{0}100.
\]
The first, third, and fifth letters give the starting state.
In general, given the starting phase, a word of length at least
$2h$ determines the starting state of any walk reading it outside
the sink. The first $h$ deletion bits give the state in phase $h$.
In phase $h-1$ use the first $h-1$ deletion bits, beginning with
the second letter.

Fix a circuit for this language. An occurrence of a gate in a
derivation at the output corresponds to a portion of the accepting
walk. For a product the \emph{triple} consists of its start state,
the state at the join of the two operands, and its end state.

\begin{lemma}\label[lemma]{records}
In accepting derivations the following properties hold.
\begin{enumerate}
\item Each product gate that can produce a word of length at least
$2h$ has at most one triple per starting phase across all occurrences.
\item Every iteration at every star occurrence is a closed walk.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix the context of a gate occurrence. The prefix fixes its start
by forward determinism, and the suffix fixes its end by backward
determinism from the unique final state.

For the first assertion, substitute a fixed word of length at least
$2h$ at the product. The starting phase now determines the start
state, hence also the end state. This works in every context.
To fix the join, substitute a fixed word of the left operand alone.
The unchanged right operand and the end state force the original
join backwards. The fixed left word determines that join forwards
from the start.

For the second assertion, substitute the empty word at the star. Its endpoints
coincide. We can also substitute any one iteration by itself, so
that iteration must be a loop at the same state.
\end{proof}

For each product that can produce a word of length at least $2h$,
record its at most two triples from \Cref{records}. Number the $s$ gates so that every operand
precedes the gate using it. All counts below are counts of gates,
even when a product has two recorded triples.

\subsection{Forcing short extensions on a circle}\label{chain}

Take an even integer $M$ and $M/2$ independent fair bits $\xi_i$,
with indices modulo $M/2$. Place states at the $M$ positions by
\[
     v_{2i}=\xi_i\cdots \xi_{i+h-1},\qquad
     v_{2i+1}=\xi_{i+1}\cdots \xi_{i+h-1}.
\]
The edge from $v_{2i}$ deletes $\xi_i$, and the next edge appends
$\xi_{i+h}$. Thus successive states form a closed walk. We call this walk the
\emph{circle}. Circular distance is the shorter distance between
two positions around it.
Set $b=100h$ and take $M=Lb$, where the integer $L$ will grow
with $h$.
A circle is \emph{separated} if its states are distinct and no
recorded triple occurs at three positions at pairwise circular
distances at least $b/10$. In this condition we allow the three
positions in any cyclic order.

Unroll the circle and consider a nested sequence of portions
\[
       [\ell_0,r_0]\subset [\ell_1,r_1]\subset\cdots\subset[\ell_t,r_t].
\]
A step extends just one end by a positive distance less than $b/10$.
The old endpoints and the new one, in position order, must give
a recorded triple of the product used at that step. The product
numbers must strictly increase. We call such a sequence a \emph{chain}
and denote the successive product numbers by $g_1,\ldots,g_t$,
with $g_0=0$. A chain is defined by these conditions alone.
It need not arise from a derivation.

\begin{lemma}\label[lemma]{extract}
On every separated circle, for sufficiently large $L$, there is a
chain with initial length at least $M/12$, final length less than
$2M/3$, and total increase greater than $M/6$.
\end{lemma}
\begin{proof}
From $0^h$ reach $v_0$ in $2h$ edges by appending its bits in order.
Repeat the circle arbitrarily many times, then return to $0^h$
in $2h$ edges by appending zeros. Take enough repetitions that the
length exceeds $(4h)^s$.

In any derivation of this word, some star occurrence has more than
$4h$ iterations of positive length. Otherwise, deleting all empty
iterations leaves a tree of branching at most $4h$ and depth at most
$s$. It has at most $(4h)^s$ letter leaves. At most $4h$ positive
iterations of the chosen occurrence can use an edge of the two
connecting walks, since these iterations are disjoint in edges.
One lies wholly inside the repetitions. By \Cref{records} it is
a loop. Distinctness of the circle states forces its length to be
a positive multiple of $M$.

Within that iteration take an inclusion-minimal subtree of length
at least $M/3$. A union would have a child of the same length, and
a positive star would have an iteration of length at least $M$.
Thus it is a product. Both children have length less than $M/3$,
so the subtree has length less than $2M/3$.

Descend through the chosen operand of a union and the longer
operand of a product until the length first falls below $M/6$.
There is no positive star on this descent. At each product the
longer operand has length at least $M/12$ and the complementary
arc outside the product has length greater than $M/3$.
If the shorter operand had length at least $b/10$, the three
positions would give a forbidden triple. Thus each positive
decrease is less than $b/10$. Reverse the descent, omitting steps
of zero decrease. The remaining products are in increasing order
and give the desired chain.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.74cm,>=Stealth,font=\small]
\fill[Foam] (1.25,-.33) rectangle (4,2.27);
\fill[Foam] (7.3,-.33) rectangle (10.9,2.27);
\foreach \y/\l/\r in {0/4/7.3,1/2.45/7.3,2/2.45/9.5}{
 \draw[Ink,thick,|-|] (\l,\y)--(\r,\y);}
\draw[Teal,very thick,->] (4,1)--(2.45,1);
\draw[Teal,very thick,->] (7.3,2)--(9.5,2);
\draw[Slate,dashed] (4,-.3)--(4,2.3) (7.3,-.3)--(7.3,2.3);
\node at (5.65,.34) {initial portion};
\node[left,Slate] at (1.16,0) {$g_0$};
\node[left,Slate] at (1.16,1) {$g_1$};
\node[left,Slate] at (1.16,2) {$g_2$};
\draw[->,Teal] (4,2.65)--node[above]{left advance}(1.25,2.65);
\draw[->,Teal] (7.3,2.65)--node[above]{right advance}(10.9,2.65);
\end{tikzpicture}
\caption{Two steps of a chain in gate order $g_0<g_1<g_2$.
Each product records the old endpoints and the endpoint added
by the arrow. The shaded ranges remain far apart on the circle.}
\label{fig:chain}
\end{figure}

\paragraph{Cells and advances.}
Partition the $M$ positions, starting at zero, into $L$ consecutive
\emph{cells} of $b$ positions each. The $b/2$ bits indexed by even
positions in a cell are its data. These data are independent
between cells. The states in a cell use only its data and those
of the next cell in the original direction.

Order the cells backwards for the left end and forwards for the
right end, so both indices increase outwards (\Cref{fig:chain}).
The \emph{advance} of an end is the change in its cell index.
Each step increases at most one index, by at most one. A
\emph{piece} consists of consecutive steps. For a piece or the
whole chain, the \emph{range} of an end consists of all cells from
its initial through its final cell in this order.

We impose two conditions on the ranges of the \emph{whole chain}.
Their circular distance is at least four cells, and in each range
the last and first indices differ by at most $L-4$. For each end
we can therefore number its entire range within two turns of the
circle. We keep this numbering for every piece. The chain in
\Cref{extract} satisfies both conditions for large $L$, since the
initial portion and the arc outside the final portion separate the
two ranges on opposite sides. One end advances at least $L/12-2$
cells, allowing for rounding.

The \emph{gate interval} of the piece consisting of steps $i+1$
through $j$ contains all gates numbered $g_i+1,\ldots,g_j$, including
those outside the chain. Disjoint pieces have disjoint gate intervals.

\paragraph{Parameters.}
With a large integer $\Lambda$ and a small constant $\eta>0$, put
\[
 B=\left\lfloor\eta(q/b^2)^{1/13}\right\rfloor,\qquad
 T=B^2,\quad W=\Lambda B^3,\quad L=96TW .
\]
All parameters here are local to the lower bound.
Suppose, towards a contradiction, that
\begin{equation}\label{assume}
                          s\le q^2 B^3/b .
\end{equation}
We will divide the gate order into $T$ intervals. Some interval
must account for a full strip of $W$ consecutive cells traversed
by one end. We will choose the circle so that the other end can
then advance only $O(T)$ cells. Too few products touch those cells
to allow the first end to traverse its strip.

The choice of $B$ comes from excluding separated triples.
For any one data cell there are $O(L^2 b^3)$ triples of
positions whose states can involve its bits. The probability of matching
a given record at separated positions is $O(q^{-3})$.
Thus the relevant bound is
\[
     O(L^2 b^3s/q^3)=O(\Lambda^2 B^{13}b^2/q).
\]
We choose $\Lambda$ large and then $\eta$ small. All implicit
constants below are independent of these choices for sufficiently
large $h$ after both have been fixed. In particular $\log q=o(B)$.

\subsection{Choosing the circle}\label{circle}

We need to bound event probabilities after imposing constraints
on the circle. For a single forbidden event per constraint, the
distribution below conditions on avoiding all the events, as in
the Lov\'asz local lemma~\cite{HSS11}. We also need constraints on
sums. A related approach is the partial resampling method of
Harris and Srinivasan~\cite{HS19}. Here we give a direct proof
using a density. We charge each summand only to the variables it
uses, since a sum can involve many cells even when each term uses
only two. The event bound in \Cref{order} will use estimates
uniform in the data outside a specified set of cells.

\begin{lemma}[Local constraints]\label[lemma]{local}
Let finitely many independent finite-valued variables be given.
Consider finitely many constraints of the form $\sum_k f_{ak}<1$,
each with finitely many nonnegative terms. Each term depends on
a nonempty set $R_{ak}$ of the variables. Give it weight
$2^{|R_{ak}|}\E f_{ak}$. Suppose that
\begin{enumerate}
\item the sum of weights in each constraint is at most $1/2$, and
\item for each variable, the sum of weights of the terms involving
it is at most $1/2$.
\end{enumerate}
There is a distribution supported on assignments satisfying all
constraints. If an event has probability at most $\delta$ when
$r$ specified variables are resampled independently under the
original law, for every fixing of the others, its probability under
this distribution is at most $2^r\delta$.
\end{lemma}
\begin{proof}
For a set $S$ of variables and a family $J$ of constraints put
\[
 Z(S,J)=\E\prod_{a\in J}
 \left(1-\sum_{k:R_{ak}\subseteq S} f_{ak}\right)_+,
 \qquad t_+=\max(t,0).
\]
We show that for $i\in S$,
\begin{equation}\label{ratio}
                  Z(S,J)\ge\tfrac12 Z(S\setminus\{i\},J).
\end{equation}
Induct on $|S|$ simultaneously for all $J$, starting with
$Z(\varnothing,J)=1$.

First, on any smaller set $U$, deleting a constraint at most doubles
$Z$. Indeed, the loss from inserting $a$ into $J\setminus\{a\}$ is
at most
\[
 \sum_{k:R_{ak}\subseteq U}(\E f_{ak})
      Z(U\setminus R_{ak},J\setminus\{a\})
 \le \tfrac12 Z(U,J\setminus\{a\}).
\]
For the first bound, drop every term touching $R_{ak}$ in the
other factors. This only increases them and makes them independent
of $f_{ak}$. For the second, apply \eqref{ratio} on smaller sets
once for each removed variable, then use the first weight bound.

Now insert $i$ into $U=S\setminus\{i\}$. Insert the newly active
terms one at a time. A term with support $R=R_{ak}$ reduces its
factor by at most $f_{ak}$. As above, the loss in expectation is
at most
\[
  (\E f_{ak})Z(S\setminus R,J\setminus\{a\})
       \le 2^{|R|}(\E f_{ak})Z(U,J),
\]
using the deletion of one constraint and $|R|-1$ variables from
$U$. Summing over terms touching $i$ proves \eqref{ratio} by
the second weight bound.

Use the full product divided by its positive expectation as a
density with respect to the original law. Its support satisfies
all constraints. Dropping every term touching the $r$ specified
variables increases the product and raises its expectation by
at most $2^r$ by \eqref{ratio}. The resulting product depends
only on the other variables, so multiplication by the event
indicator costs a factor of at most $\delta$ in expectation.
\end{proof}

\paragraph{Which cells can a product use?}
Partition the gates in order into $T$ intervals
$I_0,\ldots,I_{T-1}$ of sizes differing by at most one.
In each orientation of the circle, start at a cell boundary and
partition the cells into strips of length $W$. Assign the strips
in order to $0,1,\ldots,T-1$, cyclically. The orientations use
the same cells in opposite orders. Also partition the circle once
into groups of $T$ consecutive cells.

A product \emph{matches} a cell if the cell contains a state
from one of its recorded triples. It matches a range if it matches
at least one cell in that range. For interval $I_j$ and cell $i$, write
\[
  d_j(i)=\frac1q\,\bigl|\{\pi\in I_j:\pi\text{ is a product matching cell }i\}\bigr|.
\]
We count a product only once per cell. A product has at most six
recorded states and a fixed state occurs at a given position with
probability at most $2/q$. The match probability is $O(b/q)$.
By \eqref{assume}, under the original independent law we have
\[
        \E d_j(i)=O(B),\qquad \sum_j\E d_j(i)=O(B^3).
\]

\begin{lemma}\label[lemma]{distribution}
For an absolute constant $C$, there is a distribution supported on
separated circles satisfying both of the following bounds.
\begin{align}
 d_j(i)&<CB &&\text{if cell $i$ is assigned to $j$ in either
 orientation},\label{strip}\\
 \sum_{i\in G}d_j(i)&<CB^3 &&\text{for every group $G$ and every $j$}.
 \label{group}
\end{align}
It satisfies the event bound of \Cref{local} with one variable
per data cell.
\end{lemma}
\begin{proof}
For \eqref{strip} and~\eqref{group}, divide the summands by the corresponding
right sides. Each term uses the data of two cells. Since $TB=B^3$,
the total weight per constraint is $O(1/C)$. Each variable affects
only two position cells. Each of these has at most two assigned
indices in \eqref{strip}. Its contribution to \eqref{group} over
all $j$ has expected numerator $O(B^3)$. This gives weight $O(1/C)$
per variable as well.

Forbid each equality of states at distinct positions and each
match of a recorded triple at three positions at pairwise circular
distances at least $b/10$. Each forbidden event is one constraint
with a single indicator term. Two distinct positions of the same
phase have equal states with probability at most $2/q$.
Indeed, both windows have length $h'\in\{h-1,h\}$.
For disjoint windows the probability is $2^{-h'}$. If they overlap
with a shift of $e<h'$ bits, equality forces periodicity with
period $e$. Only the first $e$ of the $h'+e$ bits are free, so
the probability is again $2^{-h'}$. For separated triples the three
windows are disjoint, so each specified triple has probability at
most $(2/q)^3$.

Each indicator uses at most six data cells. For a given data cell
at least one involved position must be among $O(b)$ positions in
that cell or its predecessor. Each other position has $Lb$ choices.
The sum of the indicator weights at this variable is therefore
\[
 O\!\left(\frac{Lb^2}{q}+\frac{L^2 b^3s}{q^3}\right)
       = O\!\left(\frac{Lb^2}{q}+\frac{L^2 b^2 B^3}{q}\right).
\]
The first term tends to zero and $L^2b^2 B^3/q\le96^2\Lambda^2\eta^{13}$.
Choose $C$ sufficiently large and $\eta$ sufficiently small given
$\Lambda$. Both weight bounds of \Cref{local} hold.
\end{proof}

\subsection{Counting products in gate order}\label{order}

Write $\Pr_*,\E_*$ for probability and expectation under the distribution of
\Cref{distribution}. We prove two estimates that hold together
on some circle. The first counts products individually. The
second counts the ways to select them in increasing order.

\begin{lemma}[A long advance]\label[lemma]{long}
There is an absolute $c>0$ such that with probability $1-o(1)$
the following holds for every piece of every chain satisfying
the range conditions of \Cref{chain}. If one end advances $x\ge B$
cells, the gate interval of the piece contains at least $cqx$
distinct products, each matching at least one cell in the range
of the other end.
\end{lemma}
\begin{proof}
Fix the two oriented ranges of a proposed piece and a gate interval.
For the end advancing $x\ge B$ cells, fix all data outside its
$r=x-1$ complete interior cells. Resample those $r$ cells independently
under the original law. The list of products
in the interval matching the other range is determined by the
outside data, since the two ranges are separated by at least four
cells. Write $m$ for its length.

In each interior cell some step of the piece must cross the edge
at its center. The old and new positions of the moving end give
two states in the product's triple. The third state is at the
other end, so the product belongs to the list. The two states
straddling the central edge use only bits of this cell, because
the step length is less than $b/10$ and $b/10+2h<b/2$.

For a fixed product, the probability on fresh data that it
supplies such a pair in this cell is at most
\[
        \frac{C_0}{q}\sum_{\tau=1}^{b/10}
           \tau\,2^{-\min(\lfloor\tau/2\rfloor,h-1)}
          \le\frac{C_1}{q}
\]
for absolute constants $C_0,C_1$. Indeed, at distance $\tau$ there
are at most $\tau$ pairs of positions straddling the edge. The first
state in forward order prescribes at least $h-1$ bits. The
rightmost bit of the second window lies at least $\lfloor\tau/2\rfloor$
bits farther on, so it prescribes at least
$\min(\lfloor\tau/2\rfloor,h-1)$ additional bits. There are only
constantly many choices of the two states in a record. The
geometric sum is bounded, including a tail of $O(b^2/2^h)$.
This argument works for either direction of motion.

A failure requires $m<cqx$. It also requires an increasing
subsequence of $r$ products from the list, one passing the pair
test in each successive interior cell. Indeed, no step crosses
two central edges, and product numbers increase along the chain.
We bound the probability of these necessary conditions alone.
The chosen products need not fit together into a chain.

For each of the $\binom mr$ choices, the $r$ tests use independent
data. Maximizing over the possible list lengths gives a bound
uniform in the outside data. Thus by \Cref{local} the failure
probability under $\Pr_*$ for these ranges and gate interval is at most
\[
         2^r\max_{0\le m<cqx}\binom mr (C_1/q)^r
                   \le (4eC_1 c)^r ,
\]
using $\binom mr\le(em/r)^r$ and $x/r\le2$. Choose $c$ so the
base is below $1/2$. There are $O(L^4s^2)$ choices of the two
oriented ranges and the gate interval. Since $r\ge B-1$ and
$\log(Ls)=o(B)$, the union bound gives the claim.
\end{proof}

\paragraph{Counting ordered choices.}
Choose a constant $C_2\ge1$ with $c C_2>C$, and put
\[
           P=\lceil C_2 B\rceil,\qquad \widehat P=1024P,\qquad \varphi(\theta)=\log(1+\theta).
\]
We want to use \Cref{long} on many successive pieces.
Products supplied by one piece match a cell in the opposite
range, and these cells occur in order. To count choices we give
smaller weight to a pair of consecutive matches farther apart
on the circle. The following lemma makes the cost of these gaps
explicit.

\begin{lemma}[Ordered advances]\label[lemma]{ordered}
There is a separated circle satisfying \eqref{strip} and~\eqref{group} and the
conclusion of \Cref{long} with the following additional property.
In a chain satisfying the range conditions of \Cref{chain}, partition
a contiguous segment of steps into pieces whose gate intervals all
lie in one $I_j$. Name either end first and let $(x_i,y_i)$
be the advances of the two ends on piece $i$. If every $y_i\ge1$,
then
\begin{equation}\label{ineq}
         \sum_{i:\,x_i\ge P} \varphi(x_i/P)
               \le O(B)+16\sum_i \varphi(y_i/\widehat P).
\end{equation}
\end{lemma}
\begin{proof}
Fix $I_j$ and an orientation. List the cells in this orientation
for two turns of the circle. We count tuples
\[
     (\pi_1,z_1),\ldots,(\pi_k,z_k)
\]
where $\pi_1<\dots<\pi_k$ are product numbers in $I_j$, and
product $\pi_\nu$ matches cell $z_\nu$. Require
$z_\nu-z_{\nu-1}\ge3$ for $2\le\nu\le k$ and $z_k-z_1\le L-4$.
The products in a tuple need not lie on the chain.
Give this tuple the weight
\[
        \left(\frac{2}{cqP}\right)^k
          \prod_{\nu=2}^k
            \left(1+\frac{z_\nu-z_{\nu-1}}{\widehat P}\right)^{-2}.
\]
Let $\Phi$ be the sum of these weights, including weight one for
the empty tuple. The gap factors serve two purposes. Summing over
the next cell costs only $O(\widehat P)$, independently of the circumference.
When we use a chain to obtain a lower bound on $\Phi$, the logarithm
of the same factors can be charged to the advances of the other end.

Fix a tuple of product numbers and cell indices meeting the spacing
conditions. The associated pairs of data cells are disjoint, even
across the end of a turn. A product has at most six recorded states,
each with probability at most $2/q$ at any of the $b$ positions.
Using independence under the original law and then \Cref{local},
\[
    \Pr_*(\text{all $k$ matches occur})
        \le 2^{2k}(12b/q)^k=(48b/q)^k .
\]
There are at most $2L$ choices for the first cell.
For each subsequent cell the sum of possible gap factors is at most
$\int_0^\infty(1+\theta/\widehat P)^{-2}\,d\theta=\widehat P$. Hence
\[
    \E_* \Phi\le 1+2L\sum_{k\ge1}\binom{|I_j|}{k}
              \left(\frac{96 b \widehat P}{c q^2 P}\right)^k
           \le 1+2L\exp(O(B)),
\]
where $|I_j|\le 2q^2B/b$ by \eqref{assume}. By Markov's inequality
with factor $8T$, the probability of exceeding $8T\E_*\Phi$ for
any of the $2T$ choices of interval and orientation is at most
$1/4$. Since $\log(16TL)=o(B)$, we can fix a circle satisfying
\Cref{long} and $\log\Phi=O(B)$ for all these choices.

Number the entire range of the second end within the same two
turns, as in \Cref{chain}. Number the pieces in order
and fix one residue class modulo four. Within that class select
the pieces with $x_i\ge P$. For each selected piece choose one
of the at least $cqx_i$ products given by \Cref{long} and pair
it with the first cell of its second range that it matches.
These choices give distinct tuples. The gate intervals are
disjoint and ordered. At least three pieces intervene between
successive selections. Each advances the second end by at least
one cell, so consecutive matched indices differ by at least three.
Since all matched cells lie in the range of the second end
over the whole chain, $z_k-z_1\le L-4$ for every nonempty tuple.

Before the gap factors, each selected piece contributes at least
$2x_i/P\ge 1+x_i/P$ to the sum of weights. For successive selected
pieces $i<i'$, the gap between the matched cells is at most
$\sum_{\mu=i}^{i'} y_\mu$.
As $\varphi(x+y)\le \varphi(x)+\varphi(y)$ and each piece occurs in at most two
such sums, the total loss in the logarithm from the squared gap
factors is at most $4\sum_i \varphi(y_i/\widehat P)$. In other words, writing $R$ for the selected indices, we have
\[
     \Phi\ \ge\ \prod_{i\in R}(1+x_i/P)
                    \prod_i(1+y_i/\widehat P)^{-4}.
\]
Taking logarithms and summing over the four residue classes
gives \eqref{ineq}.
\end{proof}

\subsection{Finishing the lower bound}\label{finish}

\begin{proof}[Proof of \Cref{thm:lower}]
Fix the circle from \Cref{ordered} and a chain from \Cref{extract}.
Choose an end $U$ advancing at least $L/12-2$ cells and
write $V$ for the other end.

\paragraph{One strip in one gate interval.}
Excluding its initial cell, $U$ enters at least $8TW-2$ successive
cells, since $L=96TW$. They contain a full cycle of $T$ strips
assigned to $0,\ldots,T-1$ in order, as each cycle has length $TW$.
For every cell in these strips, label its first arrival by the
index of the gate interval of the product advancing $U$ into it.
Each cell is reached since one step advances by at most one cell.
These labels are nondecreasing.

Choose the first strip $j$ whose last label is at most $j$.
Such a strip exists since every label is at most $T-1$.
For $j>0$ the preceding strip ended with a label at least $j$.
For $j=0$ all labels are nonnegative. Thus every label of strip
$j$ equals $j$. Take the steps after the first arrival through the
last arrival in this strip. Their gate interval lies in $I_j$,
including any products extending $V$, and $U$ advances $W-1$ cells.

\paragraph{How far can $V$ advance?}
Cut this segment each time $V$ advances another $P$ cells.
Let $N$ be the number of completed pieces and $u_i$ the advance
of $U$ on piece $i$. Each $u_i$ is at least one. Otherwise \Cref{long} would supply at least $cqP>CBq$
products in $I_j$ matching a single cell of the strip, contrary
to \eqref{strip}.

Put $\Psi=\sum_{i=1}^N \varphi(u_i/\widehat P)$. Apply \eqref{ineq} with $V$
first. Every completed piece contributes $\varphi(P/P)=1$ on the left,
and the $u_i$ are positive, as required. Then apply \eqref{ineq}
with $U$ first. Pieces with $u_i<P$ contribute at most $\varphi(P/\widehat P)$
each to $\Psi$, and on the others $\varphi(u_i/\widehat P)\le \varphi(u_i/P)$. Thus
\begin{align*}
 N&\le O(B)+16\Psi,\\
 \Psi&\le N \varphi(P/\widehat P)+\sum_{i:\,u_i\ge P} \varphi(u_i/P)
      \le O(B)+17N \varphi(1/1024).
\end{align*}
As $272\log(1+1/1024)<1/2$, substitution gives $N=O(B)$.
Including the unfinished piece, $V$ advances at most
$(N+1)P=O(B^2)=O(T)$ cells.

\paragraph{Too few products.}
The range of $V$ meets only $O(1)$ groups of $T$ cells.
By \eqref{group} only $O(qB^3)$ products in $I_j$ match this range.
Yet \Cref{long} requires at least $cq(W-1)$ such products,
where $W=\Lambda B^3$. The implicit constant is absolute.
Fix $C,c,C_2$, then take $\Lambda$ large enough for a contradiction,
$\eta$ sufficiently small and $h$ sufficiently large.
Thus \eqref{assume} fails and
\[
  s>\frac{q^2 B^3}{b}
    =\Theta\!\left(\frac{q^2}{b}
             \left(\frac{q}{b^2}\right)^{3/13}\right)
    =\Theta\!\left(\frac{q^{29/13}}{h^{19/13}}\right).
\]
Take the largest power of two $q=2^h$ with $3q/2+1\le n$.
Then $q=\Theta(n)$ and $h=\Theta(\log n)$, proving the claim.
\end{proof}

\clearpage
\section{Conclusion}\label{conclusion}

Up to polylogarithmic factors, computing the language of returns to
one state of a binary DFA can require as many gates as computing
all walk languages in a sparse graph. Two questions remain.

\paragraph{What is the optimal logarithmic factor?}
For binary DFAs our bounds on worst-case circuit size are
\[
   \Omega\!\left(\frac{n^{29/13}}{(\log n)^{19/13}}\right)
   \qquad\text{and}\qquad
   O\!\left(n^{29/13}(\log n)^{C_3}\right)
\]
for some absolute constant $C_3$. We leave $C_3$ unspecified.
In particular, the estimates in \Cref{sets} use polynomial bounds
in $\log n$ for the disperser degree and the time to compute a
neighbor.

\paragraph{How does the exponent depend on the number of transitions?}
For each binary NFA, consider the minimum size of an equivalent
regex circuit. Let $R(n,m)$ be the maximum of this quantity over
NFAs with at most $n$ states and at most $m$ transitions, counting
$\eps$-transitions. Assume $n\le m\le n^2$.

Updating one row or column costs $O(m)$, including the scan of all
transitions. The sequence in \Cref{ext} still uses
$\Ot(n\ell^{3/5})$ individual updates, since it depends only on $n$
and $\ell$. The cost of joining the middle portions is unchanged,
and \Cref{transfer} already allows $O(n^2)$ edges. With
$k=\lceil(n^2/m)^{5/13}\rceil$, the proof of \Cref{thm:upper}
therefore gives a deterministic construction in time and size
\[
    \Ot\!\left(nm k^{3/5}+n^3/k^2\right)
       =\Ot\!\left(n^{19/13}m^{10/13}\right).
\]

For the lower bound, apply \Cref{thm:lower} with state budget
$\lfloor n/2\rfloor$. The resulting DFA has at most $n\le m$
transitions. Also apply the binary NFA lower bound
of~\cite[Theorem~2]{KU26} with state budget
$n'=\lfloor\sqrt{m/2}\rfloor\le n$. This NFA has no
$\eps$-transitions, so it has at most $2(n')^2\le m$ transitions.
Together these examples give
\[
  R(n,m)=\Omega\!\left(\max\left\{
    \frac{n^{29/13}}{(\log n)^{19/13}},
    \frac{m^{3/2}}{(\log m)^{3/2}}\right\}\right).
\]

For $m=\lfloor n^{1+\gamma}\rfloor$ with $0\le\gamma\le1$, we obtain
\[
   \max\left\{\frac{29}{13},\frac{3(1+\gamma)}2\right\}-o(1)
   \ \le\ \frac{\log R(n,m)}{\log n}
   \ \le\ \frac{29+10\gamma}{13}+o(1).
\]
The exponents agree at $\gamma=0$ and $\gamma=1$.
What is the optimal exponent for $0<\gamma<1$?

\clearpage
\pdfbookmark[1]{References}{refs}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}